\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\RR}{\mathbb R}

\title[A crystal that can bend]{A crystal that can bend:\\ gravity from the lengths of a tetrahedron}
\author{D. Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}
\subjclass[2020]{83C27, 83D05, 52B15, 52C07, 81T25}
\keywords{Regge calculus, linearised gravity, 24-cell, tetrahedron, gauge symmetry, lattice}
\begin{document}
\begin{abstract}
A tetrahedron has six edges. If we add a point above it, in the fourth dimension, there are four edges more. The ten lengths give exactly the ten numbers of the metric inside this figure. In our crystal of points and holes the whole space is divided in rooms of this type, all equal, and here we let their lengths change with the law of Regge, where the curvature is a missing angle. We show that around the flat crystal every displacement of the points and of the holes costs nothing, at any wavelength, i.e., the linear symmetry of gravity is exact also on the crystal, and that at long wavelength the law is the linear theory of Einstein, with its two waves that move as the light. There are also two waves too many, in which the three pairs of opposite edges of the tetrahedron become different, and a term with one new number removes them. For one value of this number the first trace of the crystal in the speed of the waves disappears. A scalar and the light, if they are interpolated in the rooms, feel the same metric. The honest counterpart is that the law of Regge is assumed, that the strength of gravity and the new number are free, that all this is classical and linear, that curvature breaks the symmetry, and that the quantum fluctuations of a scalar field, as we compute them, break it also in the flat crystal.
\end{abstract}
\maketitle

\section{Introduction: a tent}
A tent is made of rods. If we know the length of each rod we know the tent, and we do not need to say where it is. In this work we use this simple fact for the gravity.

In \cite{C8} we have seen that a finite symmetry in four dimensions, together with the gauge symmetry of a field with two indices, gives the linear theory of Einstein. The gauge symmetry was assumed. In \cite{C13} we proved that, if this symmetry is exact and if there are no other fields, the gravitational waves cannot show a trace of a fixed solid at first order in their interaction. Hence the trace of a rigid crystal is in conflict with a gravity that acts on itself. At the end of \cite{C8} we wrote that one should consider a crystal whose shape can change, as in the calculus of Regge \cite{Re}, and we asked if the solids have a special role there. This is what we do here. \emph{Is the crystal in conflict with the symmetry of gravity, or is it only its rigidity?}

The answer is only partial. In the linear theory the symmetry can be exact also on a rigid lattice \cite{C8}, but there it is imposed on the field, and it does not move the points. Here it is not imposed, because it is the displacement of the points and of the holes. When there is curvature it is broken also here, hence the conflict of \cite{C13} is made softer, but it is not solved. The results are in Table \ref{tab:syn}.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}lll@{}}\toprule
question & answer & where\\\midrule
which numbers describe the shape? & the ten lengths of a room & Sec.~2\\
is the symmetry of gravity exact? & yes in the linear theory, at any wavelength & Thm.~\ref{thm:zero}\\
which law at large distances? & the linear theory of Einstein & Thm.~\ref{thm:ein}\\
is there something more? & two modes, removed by a term with a number $\lambda$ & Sec.~5\\
do matter and light feel one metric? & yes, if they are interpolated in the rooms & Prop.~\ref{prop:one}\\
and with the quantum fluctuations? & the symmetry is lost & Sec.~8\\\bottomrule
\end{tabular}
\caption{\emph{Synoptic table.}}\label{tab:syn}
\end{table}

\emph{What was known.} Almost everything in the method is known. The idea to describe gravity with lengths is due to Regge \cite{Re}. Ro\v cek and Williams \cite{RW} studied small deformations of a flat hypercubic lattice, divided in simplices. They found the modes that are displacements of the vertices, and the linear theory of Einstein at long wavelength. The second variation for one simplex was studied by Dittrich, Freidel and Speziale \cite{DFS}, and the linear theory in three dimensions, with the convergence of its eigenvalues, by Christiansen \cite{Chr}. Sorkin studied the evolution in time \cite{So1} and the electromagnetic field on a simplicial net \cite{So2}. Bahr and Dittrich \cite{BD} showed that the symmetry is not exact for solutions with curvature. The law of Regge on the lattice $D_4$, i.e., on the points of our crystal, was studied very recently by Kulkarni \cite{Kul}. There each hole is not a vertex, and its surroundings are divided by means of one diagonal. He finds the displacements as exact zero modes, other zero modes in the diagonals, and the static field of a mass. On the same lattice MacGeorge \cite{Mac} calculates the waves at any wavelength in closed form, and finds that the two polarisations have different speeds, with a formula that we find again in Sec.~5. A double refraction was found also on the hypercubic lattice, by Washburn and Allahyarov \cite{WA1}. \emph{The works of Kulkarni and MacGeorge are the closest precedents of this one.}

\emph{What we do.} We add the holes as vertices. In \cite{C24} the matter goes from point to point through the holes of one of the three classes, and here we take all of them, because the $24$-cell exchanges the three classes. Then no diagonal has to be chosen, and all the symmetries of the $24$-cell remain. We give short proofs, we count the modes, and we see what a new term at the holes can do. We do not claim that the single steps are new.

\section{The rooms of the crystal}
\subsection{Ten lengths and ten numbers} The metric of a space with four dimensions is a symmetric matrix $g_{ij}$, i.e., it has $\frac{4\cdot5}2=10$ numbers. A solid with five vertices in this space, that we call a \emph{room}, has $\binom52=10$ edges. We find this coincidence beautiful, and it is not an accident. In dimension $n$ the simplest solid has $n+1$ vertices and $\frac{n(n+1)}2$ edges, as many as the numbers of the metric.

\begin{lem}\label{lem:ten}
The squares of the ten lengths of a non-degenerate room determine the constant metric inside it, and the relation is linear.
\end{lem}
\begin{proof}
Let $x_1,\dots,x_4$ be the edges that start from one vertex. Then $2g(x_i,x_j)=g(x_i,x_i)+g(x_j,x_j)-g(x_i-x_j,x_i-x_j)$, and at the right-hand side there are only squares of lengths. The $x_i$ are a basis.
\end{proof}

Conversely, a metric gives the ten lengths, and ten lengths come from a metric only if they satisfy the inequalities that allow to build the room. Hence the rods are sufficient to describe a metric that is constant in each room. The rooms share their rods, thus the free numbers of a cell are $36$, and not ten for each room. If in each room the metric is constant, two rooms with a common wall agree on it, because the wall has the same rods from both the sides. No names for the points are used, and for this reason Regge gave to his work the title ``General relativity without coordinates''.

\subsection{One hole and four points} The points of our crystal are the integer vectors of $\RR^4$ with even sum, that we call $\Lambda$. A hole is a vector of $\Lambda^*$ that is not in $\Lambda$, i.e., an integer vector with odd sum or a vector with half-integer components. The unit of length is $a$. Each hole $h$ has eight points at distance one, on four orthogonal axes, $h\pm f_1,\dots,h\pm f_4$. We choose one sign for each axis, and we take the room
\begin{equation}\label{room} \{\,h,\;h+s_1f_1,\;h+s_2f_2,\;h+s_3f_3,\;h+s_4f_4\,\},\qquad s_i=\pm1 . \end{equation}
The four points have mutual distances $\sqrt2$, hence they are a regular tetrahedron, and the hole is above it (Fig.~\ref{fig:room}). The three pairs of opposite edges of this tetrahedron are the three families of \cite{C12}.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.25]\draw[line width=1.5pt,gray!55!black] (0.000,1.281)--(1.146,-0.601);\draw[line width=1.5pt,gray!55!black] (0.000,1.281)--(-0.094,-0.028);\draw[line width=1.5pt,gray!55!black] (0.000,1.281)--(-1.052,-0.652);\draw[line width=1.5pt,gray!55!black] (1.146,-0.601)--(-0.094,-0.028);\draw[line width=1.5pt,gray!55!black] (1.146,-0.601)--(-1.052,-0.652);\draw[line width=1.5pt,gray!55!black] (-0.094,-0.028)--(-1.052,-0.652);\draw[line width=.8pt,blue!70!black,dashed] (0.000,1.281)--(2.700,1.100);\draw[line width=.8pt,blue!70!black,dashed] (1.146,-0.601)--(2.700,1.100);\draw[line width=.8pt,blue!70!black,dashed] (-0.094,-0.028)--(2.700,1.100);\draw[line width=.8pt,blue!70!black,dashed] (-1.052,-0.652)--(2.700,1.100);\shade[ball color=red!80] (0.000,1.281) circle(0.09);\shade[ball color=red!80] (1.146,-0.601) circle(0.09);\shade[ball color=red!80] (-0.094,-0.028) circle(0.09);\shade[ball color=red!80] (-1.052,-0.652) circle(0.09);\shade[ball color=blue!60] (2.700,1.100) circle(0.12);\node[font=\small] at (3.2,1.35) {hole};\node[font=\small] at (.7,-1.55) {six rods of the solid, four rods to the hole};\draw[line width=1.7pt,red!75!black] (6.600,1.281)--(7.746,-0.601);\draw[line width=1.7pt,red!75!black] (6.506,-0.028)--(5.548,-0.652);\draw[line width=1.7pt,blue!70!black] (6.600,1.281)--(6.506,-0.028);\draw[line width=1.7pt,blue!70!black] (7.746,-0.601)--(5.548,-0.652);\draw[line width=1.7pt,orange!85!black] (6.600,1.281)--(5.548,-0.652);\draw[line width=1.7pt,orange!85!black] (7.746,-0.601)--(6.506,-0.028);\shade[ball color=gray!60] (6.600,1.281) circle(0.09);\shade[ball color=gray!60] (7.746,-0.601) circle(0.09);\shade[ball color=gray!60] (6.506,-0.028) circle(0.09);\shade[ball color=gray!60] (5.548,-0.652) circle(0.09);\node[font=\small] at (6.60,-1.55) {three pairs of opposite edges};\end{tikzpicture}
\caption{\emph{On the left a room, i.e., a tetrahedron and a hole above it in the fourth dimension, with its ten rods. On the right the three pairs of opposite edges.}}\label{fig:room}
\end{figure}

\begin{prop}[the rooms]\label{prop:rooms}
The rooms \eqref{room} fill the space. In each cell of the crystal there are $48$ rooms, with volume $\frac1{24}$, and $36$ edges, i.e., $24$ between a point and a hole and $12$ between two points. All the rooms are equivalent under the symmetries of the crystal, and the symmetries of one room are the $24$ permutations of its tetrahedron. Each room has one point of each of the four kinds, i.e., of the four classes of $\Lambda$ modulo $2\Lambda^*$. Finally each room is on one side of every mirror $n\cdot x=m$, where $n$ is one of the $24$ shortest vectors of $\Lambda^*$ and $m$ is an integer.
\end{prop}
\begin{proof}
The eight points around a hole are the vertices of a cell of dimension four, the hyperoctahedron, and it is well known that these cells fill the space. The four axes divide it in $16$ rooms. In a cell of volume $2$ there are three holes, hence $48$ rooms. The symmetries that fix a hole are the $384$ signed permutations of its axes \cite{C12}. They exchange the $16$ rooms, and $384/16=24$. The other statements are a finite check. For the mirrors it is sufficient to see that in each room the numbers $n\cdot x$ are between two consecutive integers.
\end{proof}

For a hypercubic lattice one has to cut the cubes along some diagonals, and a part of the symmetry is lost. The same happens in \cite{Kul}, where one diagonal of the hyperoctahedron is chosen. Here the holes do the work.

\section{Curvature is a missing angle}
On a table we can put six equal triangles around a point. If we remove one of them and we close the paper, we obtain a cone (Fig.~\ref{fig:cone}). Each triangle is still flat, and the curvature is all in the vertex. It is the missing angle $\varepsilon$, here $60$ degrees. In dimension three the pieces are tetrahedra, and they turn around an edge. In dimension four they are our rooms, and they turn around a \emph{triangle}. Let $\theta$ be the angle of a room at one of its triangles $t$. The missing angle is
\begin{equation}\label{eps} \varepsilon_t=2\pi-\sum_{\text{rooms around }t}\theta , \end{equation}
and it can also be negative. The law of Regge says that the action is
\begin{equation}\label{regge} S_R=-\frac1{8\pi G}\sum_t A_t\,\varepsilon_t , \end{equation}
where $A_t$ is the area of the triangle. This sum replaces $\frac12\int\sqrt g\,R$. It is a measure of how much the crystal does not close, where each defect counts for the size of the place where it lives.

\begin{figure}[ht]\centering
\begin{tikzpicture}[scale=1.15]\filldraw[fill=blue!12,draw=gray!60!black,line width=.7pt] (0.000,0)--(0.000,1.300)--(-1.126,0.650)--cycle;\filldraw[fill=blue!22,draw=gray!60!black,line width=.7pt] (0.000,0)--(-1.126,0.650)--(-1.126,-0.650)--cycle;\filldraw[fill=blue!12,draw=gray!60!black,line width=.7pt] (0.000,0)--(-1.126,-0.650)--(-0.000,-1.300)--cycle;\filldraw[fill=blue!22,draw=gray!60!black,line width=.7pt] (0.000,0)--(-0.000,-1.300)--(1.126,-0.650)--cycle;\filldraw[fill=blue!12,draw=gray!60!black,line width=.7pt] (0.000,0)--(1.126,-0.650)--(1.126,0.650)--cycle;\filldraw[fill=blue!22,draw=gray!60!black,line width=.7pt] (0.000,0)--(1.126,0.650)--(0.000,1.300)--cycle;\shade[ball color=red!80] (0.000,0) circle(.09);\filldraw[fill=blue!12,draw=gray!60!black,line width=.7pt] (4.200,0)--(3.550,1.126)--(2.900,0.000)--cycle;\filldraw[fill=blue!22,draw=gray!60!black,line width=.7pt] (4.200,0)--(2.900,0.000)--(3.550,-1.126)--cycle;\filldraw[fill=blue!12,draw=gray!60!black,line width=.7pt] (4.200,0)--(3.550,-1.126)--(4.850,-1.126)--cycle;\filldraw[fill=blue!22,draw=gray!60!black,line width=.7pt] (4.200,0)--(4.850,-1.126)--(5.500,-0.000)--cycle;\filldraw[fill=blue!12,draw=gray!60!black,line width=.7pt] (4.200,0)--(5.500,-0.000)--(4.850,1.126)--cycle;\shade[ball color=red!80] (4.200,0) circle(.09);\draw[red!75!black,line width=1.1pt,<->] (4.2,0)++(62:.8) arc(62:118:.8);\node[red!75!black] at (4.2,1.05) {$\varepsilon$};\node[font=\small] at (0,-1.6) {six triangles, flat};\node[font=\small] at (4.2,-1.6) {five triangles, a missing angle};\end{tikzpicture}
\caption{\emph{The curvature in dimension two. In dimension four the red point is a triangle, and around it there are the rooms.}}\label{fig:cone}
\end{figure}

If we change the lengths, the angles change, but by the identity of Schl\"afli $\sum_tA_t\,d\theta_t=0$ in each room. Therefore
\begin{equation}\label{schl} d\Bigl(\sum_tA_t\varepsilon_t\Bigr)=\sum_t\varepsilon_t\,dA_t , \end{equation}
and the flat crystal, where all the $\varepsilon_t$ are zero, is a solution. The second variation in a flat crystal is
\begin{equation}\label{second} d^2\Bigl(\sum_tA_t\varepsilon_t\Bigr)=\sum_tdA_t\,d\varepsilon_t . \end{equation}

\section{The symmetry is exact, and the law is the one of Einstein}
\begin{thm}[the exact symmetry]\label{thm:zero}
Let us consider the small changes of the lengths of a flat crystal. If the change is produced by a displacement of the vertices, it is in the kernel of \eqref{second}, for any displacement and at every wavelength.
\end{thm}
\begin{proof}
If we move the vertices in the flat space the crystal remains flat, hence $d\varepsilon_t=0$ for all the triangles. The form \eqref{second} is symmetric in the two variations, and it is zero if one of them has $d\varepsilon=0$.
\end{proof}

The proof is one line, and it is valid for any division of a flat space, as it is known since \cite{RW}. The displacements $\xi$ of the vertices are the gauge transformations $h\mapsto h+\partial\odot\xi$ of \cite{C8}. In a cell there are one point and three holes, thus for each wave vector there are $16$ zero modes among the $36$ lengths. \emph{In a crystal that can bend the linear symmetry of gravity is the freedom to move the points and the holes.} On a rigid lattice an exact symmetry of the linear theory is also possible \cite{C8}, but it does not have this meaning. In \cite{C8} we had to put this symmetry in the hypotheses, while here it follows from \eqref{regge}, i.e., from the fact that only the lengths are physical and that the action sees only the missing angles.

For the other $20$ modes we need the term of the next section, that depends on a number $\lambda$ and that does not change anything for a displacement.

\begin{thm}[Einstein at large distances]\label{thm:ein}
Let $0<\lambda<1$. Let the metric $h_{ij}$ change slowly in space, let the change of the square of each rod be the mean of $h$ along the rod, applied to its vector, and let us eliminate all the other lengths with their equations. At the lowest order in the wave vector $p$ the action is the linear action of Einstein, with the constant $G$ of \eqref{regge}.
\end{thm}
\begin{proof}
At $p=0$ the quadratic form on the $36$ lengths has a kernel of dimension $22$, i.e., the $10$ constant metrics and the $12$ displacements of the holes with respect to the points (computed). With the symmetry of Theorem \ref{thm:zero} we can put to zero the displacements of the holes. The $14$ lengths that remain have an invertible matrix, hence they can be eliminated, and the result is a form $K(p;h,h)$ that is analytic in $p$. It is zero for $p=0$, because a constant deformation leaves the crystal flat. The terms of degree one are zero because the crystal is symmetric with respect to its centre. If $h=\partial\odot\xi$, the mean of $h$ along a rod is exactly the change given by the displacement $\xi$ of its two vertices. Hence by Theorem \ref{thm:zero} the form $K$ has the gauge symmetry. The rule that gives the lengths does not choose a direction, thus $K$ is also invariant under the group of the $24$-cell, that is irreducible. By the theorem of \cite{C8} there is only one form of degree two in $p$ with these properties, up to a factor, and it is the one of Einstein. The factor was computed, and it is the one of $\frac12\int\sqrt g\,R$.
\end{proof}

Here we see what the solid does. In \cite{C8} it was necessary to assume the gauge symmetry and then the solid selected the law. Now the first ingredient comes from the rods, and the second one from the symmetry of the rooms. The numerical control was made with the complete matrix with $36$ rows, and the difference from the theory of Einstein goes to zero as $p^2$.

Of the ten components of $h$ four are gauge, and other four are fixed by the equations without a time derivative. \emph{There are two polarisations}, as in nature, and at long wavelength they have the speed that appears also in the laws of Sec.~6, i.e., the speed of light. By \cite{C13} the only consistent interaction of these waves, with two derivatives, is the one of general relativity. This is an argument for the continuum, and not a proof for the crystal.

\section{Two modes too many, and one new number}
\subsection{The three pairs of edges} With the law \eqref{regge} alone the kernel at $p=0$ has dimension $24$, and not $22$. The two additional modes are easy to describe. We change the squares of the lengths of the three pairs of opposite edges by $f_1,f_2,f_3$, in all the rooms, with
\begin{equation}\label{F} f_1+f_2+f_3=0 , \end{equation}
and we do not change the rods of the holes. This is not a deformation of a flat space, but it does not cost anything at second order. If $f$ changes slowly the cost is $\frac1{8}p^2$ on a normalised mode, hence we would have two massless particles more. They are exchanged by the permutations of the three pairs, i.e., of the three families, as the representation of dimension two of $S_3$. With the law of Regge there are therefore four waves for each wave vector, and not two. Also in this case the law of $h$ at the lowest order is the one of Einstein, because the two modes are not mixed with it (this was verified only with numbers). We do not see massless particles of this type, and for us this is a problem.

\subsection{The small sphere around a hole} We can add a term. Around a hole we consider the sphere of all the directions, that has dimension three. The rooms divide it in $16$ curved tetrahedra. Their edges are the angles $\alpha_t$ between two rods of the hole, i.e., the angles at the hole of the triangles $t$ that contain it, and the missing angles are the same $\varepsilon_t$. Then this sphere has its own law of Regge, that we write as
\begin{equation}\label{C} C_h=\frac12\Bigl(\sum_{t\ni h}\alpha_t\,\varepsilon_t+2V_h-4\pi^2\Bigr) , \end{equation}
where $V_h$ is the volume of the sphere, i.e., the sum of the solid angles of the $16$ rooms. If the crystal is flat then $V_h=2\pi^2$ and $C_h=0$. The volume is necessary. Without it the first variation in the flat crystal would be $\sum\alpha_t\,d\varepsilon_t=-2\,dV_h$, that is not zero if the edges of the tetrahedra change and the rods of the holes do not. Then the flat crystal would not be a solution. The new action is
\begin{equation}\label{Slam} S=-\frac1{8\pi G}\Bigl(\sum_tA_t\,\varepsilon_t+\lambda\,a^2\sum_hC_h\Bigr) . \end{equation}

\begin{prop}\label{prop:C}
The flat crystal is a solution for every $\lambda$, the displacements of the vertices remain exact zero modes, and at $p=0$ the two modes \eqref{F} have the restoring term $3\lambda$, in the units of \eqref{regge}. For $0\leq\lambda<1$ the form on the $20$ modes that are not displacements has $16$ positive and $4$ negative directions.
\end{prop}
\begin{proof}
For a curved tetrahedron with edges $\alpha$ and angles $\theta$ the identity of Schl\"afli is $dV=\frac12\sum\alpha\,d\theta$. Hence $dC_h=\frac12\sum\varepsilon_t\,d\alpha_t$, that is zero in the flat crystal, and the second variation is $\frac12\sum d\alpha_t\,d\varepsilon_t$. It vanishes if $d\varepsilon=0$, as in Theorem \ref{thm:zero}. The other statements were computed, the last one for $150$ wave vectors for each value of $\lambda$.
\end{proof}

For $\lambda<0$ the two modes are unstable, and for $\lambda\geq1$ the signs change. Thus the number is between $0$ and $1$, and the two modes become heavy, with a mass of the order of $\sqrt\lambda/a$. We say it clearly. \emph{The term \eqref{C} is added by hand, because we want to remove two particles, and $\lambda$ is a new free number.} It is geometric and it does not choose any direction, but it contains the fixed length $a$, and we do not know a principle that asks for it. The same term can be put around the points, with another number $\mu$, but this is not a second free number.

\begin{lem}\label{lem:euler}
Let $C_v$ be defined as in \eqref{C} for every vertex $v$, point or hole. For all the lengths that allow to build the rooms $\sum_vC_v=-2\pi^2\chi$, where $\chi$ is the Euler number of the space, and it does not depend on the lengths. Hence only the difference $\lambda-\mu$ appears in the action.
\end{lem}
\begin{proof}
As in Proposition \ref{prop:C} we have $d\sum_vC_v=\frac12\sum_t\varepsilon_t\,d\bigl(\sum_{v\in t}\alpha_{t,v}\bigr)$. The three angles of a triangle have sum $\pi$, thus the derivative is zero. For the constant, the relation of Gram gives $\frac\pi2\sum_t\theta_t-2\pi^2$ for the sum of the five solid angles of a room. If $N_k$ is the number of the simplices of dimension $k$ we obtain $\sum_vC_v=\pi^2(N_2-2N_0-2N_4)$, and in a closed space of dimension four, where $5N_4=2N_3$, this is $-2\pi^2\chi$. In a periodic crystal it is zero.
\end{proof}

Therefore we take $\mu=0$ without loss of generality, and in the following $\lambda$ is the difference. We note that both the terms keep each flat crystal as a solution, wherever its vertices are. On the hypercubic lattice Washburn and Allahyarov \cite{WA2} proved that, if one changes only the function of the area in \eqref{regge}, this request leaves only the law of Regge. The four negative directions are one for each vertex of the cell, and they are the known problem of the conformal factor \cite{GHP}. We come back to it in Sec.~7.

\subsection{A special value} At shorter wavelength the waves feel the crystal. We passed to the real time, $p=(k,iE)$, and we calculated the energies of the two waves. For small $k$ we find
\begin{equation}\label{split} \frac Ek=1\pm c(\hat k)\,(1-2\lambda)\,(ak)^2+\dots , \end{equation}
where $c=\frac1{12}$ along the axes of the cube, $c=\frac1{16}$ along the diagonals of the faces, and $c=0$ along the diagonals of the cube. These numbers agree with $c=\frac1{48}\prod_s|\hat k\times s|$, where $s$ are the four diagonals $(1,\pm1,\pm1)$ of the cube. \emph{This is the formula of MacGeorge} \cite{Mac}, that he found on the points alone. We have verified it with numbers, with an error of less than $1\%$, also in the direction $(1,2,3)$. For $\lambda=0$ each of the two speeds belongs to two of the four waves. The new fact is only the factor $1-2\lambda$. \emph{For $\lambda=\frac12$ the double refraction disappears}, together with any correction of order $(ak)^2$, in all the directions that we have tried. The first correction is then of order $(ak)^4$. Along an axis the law for $\lambda=\frac12$ is simple, i.e.,
\begin{equation}\label{disp} \cosh(aE)=\frac{5-2\cos(ak)}{2+\cos(ak)} \end{equation}
for both the waves. It is verified by the complete matrix at three wave vectors up to $ak=2.4$.

This agrees with \cite{C13} in an interesting way. There we proved that a term of this order is not compatible with an exact symmetry in the interacting theory, if there are no other light fields. In a crystal with $\lambda\neq\frac12$ the term is present, and hence, when the waves interact, the symmetry must be broken at this order. Among the values between $0$ and $1$, by \eqref{split} only $\lambda=\frac12$ passes this first test. We do not know if it passes the following ones, and we do not say that nature must choose it. For the experiments the difference is not visible, because for the gravitational waves that we observe $(ak)^2$ is smaller than $10^{-70}$ if $a$ is the length of Planck.

\section{One metric for a scalar and for the light}
A crystal that bends is useful only if all the particles see the same shape. We put a scalar field on the vertices, i.e., on the points and also on the holes, and inside each room we interpolate it linearly. This is not the matter of \cite{C24}, that is only on the points. The electromagnetic potential is on the edges, i.e., a number $A_{ij}$ for each rod. If $\ell_i$ is the linear function that is $1$ in the vertex $i$ of the room and $0$ in the others, the interpolation is $\sum A_{ij}(\ell_i\,d\ell_j-\ell_j\,d\ell_i)$. These are the forms of Whitney \cite{Wh}, and the field on the triangles is their exterior derivative. The actions are the usual integrals on each room, with the metric of Lemma \ref{lem:ten}.

\begin{prop}[one metric]\label{prop:one}
Let the crystal be deformed by a linear map, with metric $g$, and let the points and the holes in a cell be moved in any way, such that no room is turned inside out. Then at large distances the scalar has exactly the action with $\sqrt g\,g^{-1}$, and the light the one with $\sqrt g\,\Lambda^2g^{-1}$, i.e., the ones of the continuum in the same metric $g$.
\end{prop}
\begin{proof}
A linear function is interpolated exactly, and also a potential with a constant field, up to a gauge transformation. For these fields the variation of the action is the integral of a constant times a derivative, that is zero on a periodic perturbation. Hence they are the solutions, and their action is the one of the continuum.
\end{proof}

The displacements of the vertices are not felt, exactly as for the gravity. The proof does not use our solid, and it holds for any division in rooms. What the solid gives is that no room is special. For a metric that changes slowly in space the corrections contain the derivatives of the metric. We stress the hypothesis, i.e., that the fields are interpolated and that they have no other weights. With other laws on the edges, that are possible, the scalar and the light may see two different metrics. The fermions with a definite handedness are not treated here.

\section{The mirrors, and a sign that is wrong}
In \cite{C24} the crystal has a real time because it can be cut by a mirror in two halves, that communicate only by means of the wall. For the lengths the cut is good. By Proposition \ref{prop:rooms} each room is on one side of the mirrors, and the actions \eqref{regge} and \eqref{Slam}, apart from the constant, are sums on the rooms and on the triangles, where a triangle on the wall can be divided in two equal parts. If $\ell_0$ are the lengths on the wall and $\ell_\pm$ the ones on the two sides, the action is $B(\ell_0,\ell_+)+B(\ell_0,\ell_-)$. Hence, for a function $F$ of one side and its reflection $\Theta F$,
\begin{equation}\label{rp} \int \overline{\Theta F}\,F\,e^{-S}=\int d\ell_0\,\Bigl|\int d\ell_+\,F\,e^{-B(\ell_0,\ell_+)}\Bigr|^2\geq0 , \end{equation}
if the measure on the lengths is a product of positive factors, one for each room and for each rod, and if the integral exists. The last word is the problem. Already for small changes the four negative directions of Proposition \ref{prop:C} make the integral infinite, unless the lengths are bounded from below and from above. With such bounds \eqref{rp} is true, but the bounds are another choice by hand, and we do not know which theory remains at large distances.

\section{What is still missing}
Theorem \ref{thm:zero} is about a flat crystal. If there is curvature, the displacement of a vertex changes the action. This was shown for the solutions of the calculus of Regge in \cite{BD}, and for us the consequence is that the symmetry is only approximate, and that it becomes better if the curvature is small on the scale of a room.

There is a more serious difficulty, that appears also without curvature. We take a quantum scalar on the vertices, with the action of Sec.~6, and we move the layers $x_4=m$ of the flat crystal as a slow wave with a small strain $s$, so that the room between two layers is deformed linearly. In the continuum nothing has happened. Hence the fluctuations of the scalar, i.e., half the logarithm of the determinant of its operator, should give a constant. We calculated their contribution for a unit volume, for a wave vector $q$ along $x_4$. In the units $a=1$ it is
\begin{equation}\label{adv} \tfrac12\langle s^2\rangle\,(C_0+C_2\,q^2+\dots),\qquad C_2=+0.0384\ \text{(compression)},\quad C_2=-0.0009\ \text{(shear)} . \end{equation}
The number $C_0$ can be removed by an additional function of the lengths of each room, but $C_2$ cannot, because in such a wave each room feels only its own strain. One would need a term that connects different layers, adjusted by hand. \emph{Thus the symmetry, that is exact for the classical linear law, is not kept by the fluctuations of this scalar.} The number is small, but it is not zero. It is known that also for the lengths themselves there is no local measure that does not depend on the division in rooms, in four dimensions and already in the linear theory \cite{DKS}. This request is stronger than the symmetry of the displacements, but the two are related. Therefore a crystal that can bend is a classical answer to our question, and not yet a quantum one.

\section{The accounts}
The accounts are in Table \ref{tab:acc}. In \cite{C7} gravity was an additional assumption, i.e., a field with two indices and an exact gauge symmetry. It can be replaced by another one, i.e., \emph{the lengths of the crystal are free and they follow the law of Regge.} It is an exchange, but we think that it is a good one, because the new field is the crystal itself, and the symmetry is a consequence.

\begin{table}[ht]\centering\small
\begin{tabular}{@{}lp{.8\textwidth}@{}}\toprule
proved & ten lengths are ten numbers (Lem.~\ref{lem:ten}); the term at the points is not independent (Lem.~\ref{lem:euler}); \textbf{the displacements are exact zero modes of the flat crystal} (Thm.~\ref{thm:zero}); the linear law of Einstein at large distances, where the dimension of the kernel and the factor are computed (Thm.~\ref{thm:ein}); one metric for a scalar and for the light (Prop.~\ref{prop:one}); the cut along the mirrors, for bounded lengths\\\addlinespace
computed & two massless modes more, without the new term; the signs for $0\leq\lambda<1$; the double refraction \eqref{split}, that disappears for $\lambda=\frac12$; the cost \eqref{adv} of a wave without curvature\\\addlinespace
known & the calculus of Regge and its linear theory \cite{Re,RW,DFS,Chr}; the same law on the points alone, and the formula of the double refraction for $\lambda=0$ \cite{Kul,Mac}; the broken symmetry with curvature \cite{BD}; the absence of a local measure \cite{DKS}\\\addlinespace
assumed & the law of Regge; the term \eqref{C} at the holes; fields interpolated in the rooms\\\addlinespace
free & Newton's constant, the number $\lambda$, the bounds on the lengths; also a cosmological constant is allowed\\\addlinespace
open & the quantum theory and its symmetry; the negative directions; the chiral fermions on a deformed crystal; why the law of Regge\\\bottomrule
\end{tabular}
\caption{\emph{The accounts of this work.}}\label{tab:acc}
\end{table}

\section{Conclusions and future developments}
We started from a tetrahedron with a hole above it. Its rods are the gravitational field, the angle that is missing around its triangles is the curvature, and the law of Regge gives the waves of Einstein. In the previous works the symmetry of gravity was an hypothesis, and a rigid crystal was in conflict with it when the waves interact. In a crystal that can bend this symmetry is a consequence in the linear theory, not approximately but exactly. When the waves interact the curvature breaks it, hence the conflict is not yet solved.

The solid leaves its sign in two places. The first one is that all the rooms are equal, and no diagonal must be chosen. The second one is less pleasant, i.e., the three pairs of opposite edges want to be three different lengths, and they give two waves that nobody has seen. It is remarkable that these are the same three pairs that we have used for the families, but we do not have a use for them here, and we removed them.

We leave some problems for future works. The first one is the number $\lambda=\frac12$, where the waves become rounder than expected. It would be definitely interesting to know if there is a reason, e.g., an exact symmetry between the law of the areas and the one of the angles. The second one is to put the chiral particles on a crystal that bends. The third one, of paramount importance, is the quantum theory, where the symmetry is lost and must be recovered, if it is possible, at large distances.

\subsection*{Reproducibility} The list of the rooms, the matrix with $36$ rows, its kernel and its signs, the comparison with the theory of Einstein, the speeds of the waves also in the direction $(1,2,3)$ and with the term at the points, the equations of the scalar and of the light in $20$ deformed crystals, and the numbers in \eqref{adv} were computed with the script \texttt{bend\_v2.py}.

\section*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 and Codex GPT-6.3 Ultra following the specific requests of the Author.

\end{document}